\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\lcmop}{lcm}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\midd}{mid}
\DeclareMathOperator{\ins}{ins}
\newcommand{\E}{\mathbb{E}}
\newcommand{\occ}[1]{[#1]}
\begin{document}
\title{Homomesic linear combinations of classical patterns under Lehmer code rotation}
\hypersetup{pdftitle={Homomesic linear combinations of classical patterns under Lehmer code rotation},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 23 December 2026}
\maketitle
\begin{abstract}
Problem~4.36 of Elder, Lafreni\`ere, McNicholas, Striker, and Welch (Math.\ Comp.\ 93 (2024), 921--976) asks which permutation patterns are homomesic under Lehmer code rotation. We study linear combinations of the counts of classical patterns of a fixed length $k$ on $S_n$.

If the coefficient of each pattern is a sum of functions of the single Lehmer digits of the pattern, then the combination is homomesic, for every $k$ and every $n$. For $k=4$ and $n\ge8$ there are no other homomesic combinations, and this fails for $n=7$. It follows that the total count of a set of patterns of length~4 is homomesic for $n\ge8$ exactly when membership in the set depends on one Lehmer digit of the pattern.

For every $k\ge5$ and $n\ge k$ there are further homomesic combinations. They come from a product: the number of inversions times the number of occurrences of $213$ and $231$ is homomesic for every $n$. For $k=5$ and $n\ge9$ this product and the digit sums give all homomesic combinations, a space of dimension $12$.

The statements on $k=4$, on sets of patterns, on the product, and on all $k\ge5$ are formalized in Lean~4. The dimension for $k=5$ rests on a short argument on paper and a finite computation: exact orbit sums on $S_9$, with a rank taken modulo a prime.
\end{abstract}

\section{Results}\label{sec:results}
Write a permutation $\sigma\in S_n$ of $\{0,\dots,n-1\}$ as $\sigma_0\dots\sigma_{n-1}$. Its Lehmer code is $(L_0,\dots,L_{n-1})$ with $L_p(\sigma)=|\{q>p:\sigma_q<\sigma_p\}|$, so $0\le L_p\le n-1-p$, and the digits can be chosen independently. Lehmer code rotation replaces every $L_p$ by $L_p+1\bmod (n-p)$. All its orbits have $P_n=\lcmop(1,\dots,n)$ elements~\cite[Theorem~4.8]{elder}. A statistic $f\colon S_n\to\mathbb{Q}$ is \emph{homomesic} if its average is the same on every orbit.

For $\alpha\in S_k$ let $\occ{\alpha}(\sigma)$ be the number of occurrences of the classical pattern $\alpha$ in $\sigma$, that is, the number of $k$-subsets of positions on which the letters of $\sigma$ have the relative order $\alpha$. For $c\colon S_k\to\mathbb{Q}$ put $F_c=\sum_{\alpha\in S_k}c(\alpha)\,\occ{\alpha}$, and let
\[
 H(k,n)=\{\,c : F_c \text{ is homomesic on } S_n\,\}.
\]
Problem~4.36 of~\cite{elder} asks to characterize the homomesic patterns. No single pattern of length at least~4 is homomesic, even if some of its letters are required to be adjacent~\cite{single}, and length~3 is treated in~\cite{prior}. So the remaining question for classical patterns is the space $H(k,n)$.

Call $c$ a \emph{digit sum} if there are functions $g_0,\dots,g_{k-1}$ with
\begin{equation}\label{eq:digit}
 c(\alpha)=\sum_{j=0}^{k-1}g_j(L_j(\alpha))\qquad(\alpha\in S_k).
\end{equation}
The digit $L_j(\alpha)$ takes $k-j$ values and the digits are independent, so in~\eqref{eq:digit} the $g_j$ are determined by $c$ up to constants. The digit sums therefore form a space $D_k$ of dimension $1+\sum_{j}(k-1-j)=1+\binom k2$.

\begin{theorem}\label{thm:suff}
$D_k\subseteq H(k,n)$ for all $k$ and $n$.
\end{theorem}

\begin{theorem}\label{thm:four}
$H(4,n)=D_4$ for every $n\ge8$, and $H(3,n)=D_3$ for every $n\ge6$. Neither bound can be lowered: $\dim H(4,7)=13>7$ and $\dim H(3,5)=5>4$.
\end{theorem}

For length~3 the homomesic combinations were determined in~\cite{prior}; the case is included because the same argument covers it.

\begin{corollary}\label{cor:sets}
Let $n\ge8$ and $A\subseteq S_4$. The total count $\sum_{\alpha\in A}\occ\alpha$ is homomesic on $S_n$ if and only if there are $j$ and a set $V$ of integers with $A=\{\alpha\in S_4 : L_j(\alpha)\in V\}$.
\end{corollary}

There are $24$ such sets, including the empty set and $S_4$. For instance, all patterns beginning with their smallest letter form such a set ($j=0$, $V=\{0\}$).

Digit sums stop being the whole answer at length~5. Let $\inv=\occ{21}$ and $\midd=\occ{213}+\occ{231}$; the second counts triples of positions whose first letter has the middle value.

\begin{theorem}\label{thm:prod}
For every $n$, the statistic $\inv\cdot\midd$ is homomesic under Lehmer code rotation, with average $\frac{n(n-1)}{4}\cdot\frac13\binom n3$.
\end{theorem}

\begin{theorem}\label{thm:fail}
For every $k\ge5$ and $n\ge k$ there is a vector $c^*_{k,n}\in H(k,n)\setminus D_k$ with $F_{c^*_{k,n}}=\inv\cdot\midd$ on $S_n$. In particular $\dim H(k,n)\ge2+\binom k2$.
\end{theorem}

\begin{theorem}\label{thm:mono}
For fixed $k$ and $n\ge2k-1$ we have $\dim H(k,n+1)\le\dim H(k,n)$. Moreover $H(5,n)=D_5\oplus\mathbb{Q}\,c^*_{5,n}$ for every $n\ge9$, so $\dim H(5,n)=12$.
\end{theorem}

In particular $\dim H(k,n)$ is eventually constant in $n$. The parts of the paper have different levels of verification. The Lean statements use integer coefficients; Section~\ref{sec:formal} explains why this is no restriction.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
statement & verification\\
\midrule
Theorem~\ref{thm:suff} & Lean\\
Theorem~\ref{thm:four}, $n\ge8$, for $k=3$ and $k=4$ & Lean\\
Theorem~\ref{thm:four}, $k=3$ and $n=6,7$ & exact computation\\
Theorem~\ref{thm:four}, $\dim H(4,7)$ and $\dim H(3,5)$ & exact computation\\
Corollary~\ref{cor:sets} & Lean\\
Theorem~\ref{thm:prod} (homomesy), Theorem~\ref{thm:fail} & Lean\\
Theorem~\ref{thm:prod} (value of the average), Proposition~\ref{prop:pairs} & proof on paper\\
Theorem~\ref{thm:mono} & proof on paper, with a computation at $n=9$ for $k=5$\\
\bottomrule
\end{tabular}
\end{center}

\section{Digit sums are homomesic}\label{sec:suff}
\begin{proof}[Proof of Theorem~\ref{thm:suff}]
Fix $j$ and $v$ and let $T_{j,v}$ be the sum of $\occ\alpha$ over all $\alpha\in S_k$ with $L_j(\alpha)=v$. These sums span $\{F_c:c\in D_k\}$. The value $T_{j,v}(\sigma)$ is the number of $k$-subsets of positions in which exactly $v$ letters after the $j$-th chosen one (counting from $0$) are smaller than it. Let $p$ be the position of the $j$-th chosen letter. We choose $j$ positions before $p$, then $v$ of the $L_p$ later positions with a smaller letter, then the remaining $k-1-j-v$ among the $n-1-p-L_p$ later positions with a larger letter. With $\binom ab=0$ unless $0\le b\le a$, this gives
\begin{equation}\label{eq:T}
 T_{j,v}=\sum_{p=0}^{n-1}\binom pj\binom{L_p}{v}\binom{n-1-p-L_p}{k-1-j-v}.
\end{equation}
Each summand depends on one digit, and a single digit takes each of its values equally often on every orbit. So each summand is homomesic, and so is the sum.
\end{proof}

\section{Inserting a first letter}\label{sec:insert}
For $\tau\in S_n$ and $0\le x\le n$ let $\ins(x,\tau)\in S_{n+1}$ be the permutation with first letter $x$ whose remaining letters are in the order of $\tau$. Its Lehmer code is $(x,L_0(\tau),\dots,L_{n-1}(\tau))$.

\begin{lemma}\label{lem:push}
If $f$ is homomesic on $S_{n+1}$, then $\tau\mapsto\sum_{x=0}^nf(\ins(x,\tau))$ is homomesic on $S_n$.
\end{lemma}
\begin{proof}
Let $\rho$ denote rotation. Then $\rho^t\ins(x,\tau)=\ins(x+t\bmod(n+1),\rho^t\tau)$, and therefore
\[
 \sum_{x=0}^n\sum_{t=0}^{P_{n+1}-1}f(\rho^t\ins(x,\tau))=\sum_{t=0}^{P_{n+1}-1}\sum_{x=0}^nf(\ins(x,\rho^t\tau)).
\]
The left side does not depend on $\tau$. The right side is $P_{n+1}/P_n$ times the sum of $\sum_xf(\ins(x,\cdot))$ over the orbit of $\tau$.
\end{proof}

For $\alpha\in S_k$ let $\alpha^-\in S_{k-1}$ be the pattern of $\alpha$ without its first letter, and for $0\le i\le k-1$ let $\alpha^{(i)}\in S_k$ be obtained by moving the first letter of $\alpha$ behind the next $i$ letters, so that $\alpha^{(0)}=\alpha$.

\begin{lemma}\label{lem:rec}
For $\alpha\in S_k$ and $\tau\in S_n$,
\[
 \sum_{x=0}^n\occ\alpha(\ins(x,\tau))=(n+1)\occ\alpha(\tau)+\sum_{i=0}^{k-1}\occ{\alpha^{(i)}}(\tau)+\occ{\alpha^-}(\tau).
\]
\end{lemma}
\begin{proof}
Occurrences that avoid the first position contribute $(n+1)\occ\alpha(\tau)$. An occurrence that uses the first position consists of an occurrence of $\alpha^-$ in $\tau$ at a set $J$ of $k-1$ positions and a value $x$ in the gap between the letters of $\tau|_J$ prescribed by $\alpha$. If $g$ letters of $\tau$ lie strictly inside this gap, there are $g+1$ such $x$: inserting $x$ raises the letters $\ge x$ by one, so $x$ can be placed below, between, or above these $g$ letters. Each of the $g$ letters sits at a position $a\notin J$, and the pattern of $\tau$ on $J\cup\{a\}$ is $\alpha^{(i)}$, where $i$ is the number of positions of $J$ before $a$. For fixed $i$, the set $J\cup\{a\}$ determines $a$ as its $i$-th element, counting from $0$, so every occurrence of $\alpha^{(i)}$ arises exactly once. Summing over $J$, the $g$ letters contribute $\sum_i\occ{\alpha^{(i)}}(\tau)$ and the extra $1$ contributes $\occ{\alpha^-}(\tau)$.
\end{proof}

For $\beta\in S_{k-1}$ and $\gamma\in S_k$ let $m(\beta,\gamma)$ be the number of letters of $\gamma$ whose removal leaves the pattern $\beta$. Counting pairs of an occurrence of $\beta$ and one further position gives, on $S_n$,
\begin{equation}\label{eq:lift}
 (n-k+1)\occ\beta=\sum_{\gamma\in S_k}m(\beta,\gamma)\occ\gamma .
\end{equation}
For $n\ge k$, Lemma~\ref{lem:rec} and~\eqref{eq:lift} show that $\sum_xF_c(\ins(x,\tau))=F_{\Theta_nc}(\tau)$ with the linear map
\begin{equation}\label{eq:theta}
 \Theta_n=(n+1)I+B+\frac1{n-k+1}L,\qquad B\,\delta_\alpha=\sum_{i=0}^{k-1}\delta_{\alpha^{(i)}},\qquad L\,\delta_\alpha=\sum_\gamma m(\alpha^-,\gamma)\,\delta_\gamma ,
\end{equation}
where $\delta_\alpha$ are the unit vectors of $\mathbb{Q}^{S_k}$. By Lemma~\ref{lem:push}, $\Theta_n$ maps $H(k,n+1)$ into $H(k,n)$.

\begin{lemma}\label{lem:inj}
If $n\ge2k-1$, then $\Theta_n$ is injective.
\end{lemma}
\begin{proof}
All entries of $B$ and $L$ are nonnegative, and the diagonal entries of $B$ are at least $1$ because of $\alpha^{(0)}=\alpha$. So every diagonal entry of $\Theta_n$ is at least $n+2$. The remaining terms $i\ge1$ of $B$ add at most $k-1$ to a column. A column of $L$ has the sum $\sum_\gamma m(\alpha^-,\gamma)=k^2$, since a letter can be inserted into $\alpha^-$ at $k$ positions with $k$ values, and the result together with the inserted letter determines the position and the value. For $n\ge2k-1$ the off-diagonal entries of a column therefore add up to at most
\[
 k-1+\frac{k^2}{n-k+1}\le 2k-1<n+2 .
\]
The matrix is strictly diagonally dominant by columns, hence invertible.
\end{proof}

This proves the first statement of Theorem~\ref{thm:mono}. It also reduces the classification for a given $k$ to one value of $n$: if $\dim H(k,n_0)\le d$ for some $n_0\ge2k-1$, then $\dim H(k,n)\le d$ for all $n\ge n_0$.

\section{Lengths three and four}\label{sec:four}
\begin{proof}[Proof of Theorem~\ref{thm:four}]
By Theorem~\ref{thm:suff}, $\dim H(3,n)\ge4$ and $\dim H(4,n)\ge7$. By Section~\ref{sec:insert} it is enough to show $\dim H(3,6)\le4$ and $\dim H(4,8)\le7$. An upper bound for $\dim H(k,n)$ is $k!$ minus the rank of the differences of the vectors of orbit sums $\bigl(\sum_{\sigma\in O}\occ\alpha(\sigma)\bigr)_{\alpha\in S_k}$ over orbits $O$. Any selection of orbits gives a lower bound for this rank. For $k=4$, $n=8$, the $18$ orbits through the codes $(0,0,0,0,a,b,e,0)$ with $0\le a,b\le2$ and $0\le e\le1$ have differences of rank $17$. For $k=3$, $n=6$, the rank is $2$ (Section~\ref{sec:comp}).

For the sharpness, $S_7$ has $7!/420=12$ orbits, so $\dim H(4,7)\ge24-11=13$. Similarly $S_5$ has two orbits and $\dim H(3,5)\ge6-1=5$. The computed ranks $11$ and $1$ (Section~\ref{sec:comp}) show equality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sets}]
Sets of the given form have a digit sum as indicator function. Conversely, let the indicator function of $A$ be $g_0(L_0)+g_1(L_1)+g_2(L_2)+g_3(L_3)$; the digit $L_3$ is always $0$. Suppose two of the functions, say $g$ and $h$, are not constant on the values of their digits: $g(a)<g(a')$ and $h(b)<h(b')$. With the other digits fixed, $g(a)+h(b)<g(a')+h(b)<g(a')+h(b')$ shows that the indicator takes three different values, which is impossible. So at most one $g_j$ is not constant.
\end{proof}

\section{Products of two digits}\label{sec:prod}
For $i\ge0$ and $m\ge1$ define on $\{0,\dots,m-1\}$
\[
 \psi_i^{(m)}(a)=m^i\,B_i\Bigl(\frac{a+\frac12}{m}\Bigr),
\]
where $B_i$ is the Bernoulli polynomial. We write $\psi_i(L_p)$ for $\psi_i^{(n-p)}(L_p)$. For example $\psi_1(L_p)=L_p-\frac{n-1-p}2$, and $\psi_2(L_p)=-L_p(n-1-p-L_p)+\text{const}$, where the constant depends on $n-p$ only.

\begin{proposition}\label{prop:pairs}
Let $i+j$ be odd and let $w_{pq}=w_{qp}$ be arbitrary rational numbers. Then
\[
 \sum_{p\ne q}w_{pq}\,\psi_i(L_p)\,\psi_j(L_q)
\]
has average $0$ on every orbit of Lehmer code rotation on $S_n$.
\end{proposition}
\begin{proof}
It suffices to show that $\psi_i(L_p)\psi_j(L_q)+\psi_j(L_p)\psi_i(L_q)$ has average $0$ on every orbit, for $p\ne q$. Put $m=n-p$, $m'=n-q$, and $d=\gcd(m,m')$. Along an orbit $L_q-L_p$ is constant modulo $d$; call this constant $s$. The orbit length is a multiple of $\lcmop(m,m')$, and the pair $(L_p,L_q)$ has period $\lcmop(m,m')$ under rotation. By the Chinese remainder theorem, on an orbit the pair $(L_p,L_q)$ takes every value $(a,b)$ with $b-a\equiv s\pmod d$ equally often. So given the residue $r$ of $L_p$ modulo $d$, the digits $L_p$ and $L_q$ are independent and uniform on their residue classes.

The average of $\psi_i^{(m)}$ over the class of $r$ modulo $d$ is $\psi_i^{(d)}(r)$ for $0\le r<d$. Indeed, with $M=m/d$ and $a=r+d\ell$ the multiplication formula $\sum_{\ell=0}^{M-1}B_i\bigl(\frac{y+\ell}M\bigr)=M^{1-i}B_i(y)$ gives
\[
 \frac1M\sum_{\ell=0}^{M-1}m^iB_i\Bigl(\frac{(r+\frac12)/d+\ell}{M}\Bigr)=\frac{m^i}{M^i}B_i\Bigl(\frac{r+\frac12}d\Bigr)=\psi_i^{(d)}(r).
\]
Regard $\psi_i^{(d)}$ as a function on $\mathbb{Z}/d$ and put $h(s)=\frac1d\sum_{t\in\mathbb{Z}/d}\psi_i^{(d)}(t)\,\psi_j^{(d)}(t+s)$. The orbit average of $\psi_i(L_p)\psi_j(L_q)$ is $h(s)$. That of $\psi_j(L_p)\psi_i(L_q)$ is $\frac1d\sum_t\psi_j^{(d)}(t)\psi_i^{(d)}(t+s)=h(-s)$. The symmetry $B_i(1-y)=(-1)^iB_i(y)$ says $\psi_i^{(d)}(-1-t)=(-1)^i\psi_i^{(d)}(t)$, where $-1-t$ is represented by $d-1-t$ for $0\le t<d$. Substituting $t\mapsto-1-t$ in $h(-s)$ gives $h(-s)=(-1)^{i+j}h(s)=-h(s)$, and the two averages cancel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prod}]
We have $\inv=\sum_pL_p$. A triple counted by $\midd$ consists of a position $p$, a later position with a smaller letter, and a later position with a larger letter, so $\midd=\sum_pL_p(n-1-p-L_p)$. Hence $\inv=\sum_p\psi_1(L_p)+a_n$ and $\midd=-\sum_q\psi_2(L_q)+b_n$ with constants $a_n,b_n$, and
\[
 \inv\cdot\midd=-\sum_{p\ne q}\psi_1(L_p)\psi_2(L_q)-\sum_p\psi_1(L_p)\psi_2(L_p)+b_n\sum_p\psi_1(L_p)-a_n\sum_q\psi_2(L_q)+a_nb_n .
\]
The first sum has average $0$ on every orbit by Proposition~\ref{prop:pairs}. All other terms are sums of functions of one digit, which are homomesic.

The common orbit average is the average over $S_n$. There the digits are independent, so $L_p$ and $L_q(n-1-q-L_q)$ are uncorrelated for $p\ne q$. For $p=q$, $\psi_1(L_p)$ has mean $0$ and is uncorrelated with $\psi_2(L_p)$ by the reflection $L_p\mapsto n-1-p-L_p$, which changes the sign of $\psi_1$ and preserves $\psi_2$. So the average is $\E[\inv]\,\E[\midd]=\frac{n(n-1)}4\cdot\frac26\binom n3=\frac{n(n-1)}4\cdot\frac13\binom n3$.
\end{proof}

Both hypotheses of Proposition~\ref{prop:pairs} are needed. For $n=6$ the sum $\sum_{p<q}\psi_1(L_p)\psi_2(L_q)$, whose weights are not symmetric, has the orbit averages $-\frac13$, $0$, and $\frac13$. For symmetric weights and $i+j$ even, neither $\inv^2$ nor $\midd^2$ is homomesic on $S_6$.

\section{Length five and more}\label{sec:five}
\begin{proof}[Proof of Theorem~\ref{thm:fail}]
The product $\inv(\sigma)\midd(\sigma)$ counts pairs $(S,T)$ of an inversion $S$ and a triple $T$ whose first letter has the middle value. Here $3\le|S\cup T|\le5\le k$. A set of $u$ positions is contained in $\binom{n-u}{k-u}>0$ sets of $k$ positions. Define
\[
 c^*_{k,n}(\alpha)=\sum_{(S',T')}\binom{n-|S'\cup T'|}{k-|S'\cup T'|}^{-1},
\]
where $(S',T')$ runs over the pairs of an inversion $S'$ of $\alpha$ and a triple $T'$ of positions of $\alpha$ whose first letter has the middle value. Every pair $(S,T)$ in $\sigma$ appears in $\binom{n-|S\cup T|}{k-|S\cup T|}$ of the $k$-subsets of positions, with total weight $1$. Hence $F_{c^*_{k,n}}=\inv\cdot\midd$ on $S_n$, and $c^*_{k,n}\in H(k,n)$ by Theorem~\ref{thm:prod}.

If $c^*_{k,n}$ were a digit sum, then by~\eqref{eq:T} the function $\inv\cdot\midd$ would have the form $\sum_pG_p(L_p)$. Consider the four permutations whose code is $(a,b,0,\dots,0)$ with $a,b\in\{0,1\}$. On them
\[
 \inv\cdot\midd=(a+b)\bigl(a(n-2)+b(n-3)\bigr).
\]
The alternating sum of the four values is $2(2n-5)-(n-2)-(n-3)=2n-5\ne0$, whereas it vanishes for $\sum_pG_p(L_p)$.
\end{proof}

\begin{proof}[Proof of the second part of Theorem~\ref{thm:mono}]
The orbit sums of the $120$ patterns of length~5 on $S_9$ have differences of rank at least $108$ (Section~\ref{sec:comp}), so $\dim H(5,9)\le12$. Since $9=2k-1$, the first part gives $\dim H(5,n)\le12$ for $n\ge9$. On the other hand $D_5$ has dimension $11$ and $c^*_{5,n}\notin D_5$.
\end{proof}

\section{Computations}\label{sec:comp}
For $k=4$ the orbit sums on $S_8$ are evaluated inside Lean, and the case $n\ge9$ follows by induction in Lean, so no external program is involved. For the other finite statements a C program computes the orbit sums exactly on sampled orbits, and a Python program computes the rank modulo the prime $2^{31}-1$. Both are in the directory \path{scripts/lehmer-combinations} of the repository named in Section~\ref{sec:formal}; its \path{README.md} lists the expected bounds. A rank modulo a prime is a lower bound for the rank over $\mathbb{Q}$, so the resulting upper bounds for $\dim H(k,n)$ are rigorous.

\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$n$ & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
\midrule
$\dim H(3,n)$ & 6 & 5 & 5 & 4 & 4 & 4 & 4 & 4\\
$\dim H(4,n)$ & & 23 & 23 & 13 & 13 & 7 & 7 & 7\\
$\dim H(5,n)$ & & & 119 & 109 & 109 & 73 & 12 & 12\\
\bottomrule
\end{tabular}
\end{center}

The entries are exact. The number of orbits is $N=n!/P_n$, and the rank is at most $N-1$. In the columns up to $n=5$ for $k=3$, $n=7$ for $k=4$, and $n=8$ for $k=5$ the computed rank equals $N-1$, where $N=1,2,2,12,12,48$ for $n=3,\dots,8$. In the remaining computed columns the rank is $2$ for $k=3$ ($n=6,7$), $17$ for $k=4$ ($n=8$), and $108$ for $k=5$ ($n=9,10$, where $N=144,1440$), and the lower bounds of Theorems~\ref{thm:suff} and~\ref{thm:fail} agree with the resulting upper bounds. For $k=3$ and $n\ge8$, and for $k=4$ and $n\ge9$, the entries follow from Section~\ref{sec:insert} without further computation.

\section{Formalization}\label{sec:formal}
The Lean~4~\cite{lean} formalization (Lean~\texttt{v4.36.0} with Mathlib~\cite{mathlib} tag \texttt{v4.36.0}) is available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{300836fb2dd66dcf434f351ca6a8a6c56831a90e}). It uses the definitions of~\cite{prior}: \texttt{lehmerCodeOf}, \texttt{lehmerRot}, \texttt{occClassical}, and \texttt{IsHomomesicZ}, which states homomesy for integer-valued statistics without division. Coefficients are integers in Lean. This is no restriction: a rational vector can be multiplied by a common denominator, and if an integer vector $c$ is a digit sum, the $g_j$ can be chosen with integer values, for example $g_0(v)=c(\alpha_{0,v})$ and $g_j(v)=c(\alpha_{j,v})-c(\alpha_0)$ for $j\ge1$, where $\alpha_{j,v}$ has $L_j=v$ and all other digits $0$, and $\alpha_0$ is the identity. So an integer vector that is not a digit sum with integer functions is not a digit sum with rational functions either. For Theorem~\ref{thm:fail} the vector in Lean is a positive integer multiple of $c^*_{k,n}$. The nine new files, including the axiom check, have $2{,}050$ lines.

\begin{itemize}\raggedright
\item \path{Proofs/LehmerDigitPattern.lean}: the formula~\eqref{eq:T} (\texttt{sum\_occClassical\_digit\_eq}) and the homomesy of $T_{j,v}$ (\texttt{digit\_pattern\_sum\_homomesic}).
\item \path{Proofs/LehmerLin4_Eval.lean}, \path{LehmerLin4_Base.lean}: a verified evaluator that computes the orbit sums of all $24$ patterns on $S_8$ at once, as digits of one integer in base $2^{22}$, and its values on $18$ orbits.
\item \path{Proofs/LehmerLin4_Data.lean}: $17$ integer functionals that vanish on $D_4$, their images under the transposes of $B$ and $L$, and the integer relations that express them through the $18$ orbit sums.
\item \path{Proofs/LehmerLin4.lean}: Theorem~\ref{thm:suff} (\texttt{homomesic\_of\_digit\_sum}) and Theorem~\ref{thm:four} for $k=4$ (\texttt{classical4\_combination\_homomesic\_iff}). The induction on $n$ does not use Lemma~\ref{lem:inj}. Fifteen of the functionals are common eigenvectors of the transposed operators and the other two satisfy triangular relations, so the step from $n$ to $n+1$ divides by the positive numbers $(n-3)(n+1+b)+l$ with $(b,l)\in\{(0,0),(1,0),(2,0),(2,5)\}$.
\item \path{Proofs/LehmerLin4_Cor.lean}: Theorem~\ref{thm:four} for $k=3$ and $n\ge8$, derived from length~4 by~\eqref{eq:lift} (\texttt{classical3\_combination\_homomesic\_iff}), and Corollary~\ref{cor:sets} (\texttt{classical4\_set\_homomesic\_iff}).
\item \path{Proofs/LehmerProduct.lean}: the homomesy in Theorem~\ref{thm:prod} (\texttt{inv\_mul\_middle\_homomesic}).
\item \path{Proofs/LehmerProduct_Fail.lean}: Theorem~\ref{thm:fail} (\texttt{exists\_homomesic\_not\_digit\_sum}).
\item \path{Proofs/Check/LehmerLin4.lean}: the axiom check.
\end{itemize}
\texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} for these theorems. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The finite tables and the orbit sums are closed by kernel evaluation (\texttt{decide}, mostly in the form \texttt{decide +kernel}).

\section{What remains open}
Theorem~\ref{thm:four} answers Problem~4.36 of~\cite{elder} for linear combinations of classical patterns of length~4 and $n\ge8$, and Theorem~\ref{thm:mono} does so for length~5 and $n\ge9$. For $k\ge6$ the space $H(k,n)$ is not known. Proposition~\ref{prop:pairs} with other weights and other pairs $(i,j)$ gives candidates for further elements. Mixed combinations of vincular patterns, where some letters are required to be adjacent, are not treated here.

A literature search on 23 December 2026 (arXiv, Zenodo, GitHub, and the web) found no earlier work on the spaces $H(k,n)$ for $k\ge4$. The companion paper~\cite{adams} of~\cite{elder} treats cyclic sieving for this map.

\paragraph{Versions.} Version~1 is \href{https://doi.org/10.5281/zenodo.25545589}{doi:10.5281/zenodo.25545589}. Version~2 corrects the examples after the proof of Theorem~\ref{thm:prod}, which now show separately that symmetric weights and odd $i+j$ are needed, and clarifies the text. The theorems are unchanged.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, for the mathematics, the formalization, and the writing) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed. Version~1 was reviewed with the assistance of Gemini (Google); Version~2 incorporates the resulting corrections.

\end{document}